\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{authblk}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdftitle={Discrete Hopf Decompositions of Spherical Polytopes},pdfauthor={Daniele Corradetti}]{hyperref}
\usepackage{booktabs}
\usepackage{array}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\OO}{\mathbb{O}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\HP}{\mathbb{HP}}
\newcommand{\twoT}{2\mathrm{T}}
\newcommand{\twoO}{2\mathrm{O}}
\newcommand{\twoI}{2\mathrm{I}}
\newcommand{\Nm}{\mathrm{N}}
\newcommand{\rhoA}{\rho_{A}}
\newcommand{\rhoC}{\rho_{\CC}}
\newcommand{\rhoH}{\rho_{\HH}}
\renewcommand{\Re}{\operatorname{Re}}

\title{Discrete Hopf Decompositions of Spherical Polytopes}

\author[1,2]{Daniele Corradetti\thanks{\href{mailto:danielecorradetti@tecnico.ulisboa.pt}{danielecorradetti@tecnico.ulisboa.pt}}}
\affil[1]{Grupo de F\'{\i}sica Matem\'atica, Instituto Superior T\'ecnico, Av.\ Rovisco Pais, 1049-001 Lisboa, Portugal}
\affil[2]{Departamento de Matem\'atica, Universidade do Algarve, Campus de Gambelas, 8005-139 Faro, Portugal}
\date{}

\begin{document}
\maketitle

\begin{abstract}
The Hopf fibrations, discovered in the same year in which Dirac introduced the magnetic monopole, are the simplest non-trivial principal bundles and the geometric archetype of a gauge theory. In this work we study what remains of them when the complex, quaternionic and octonionic Hopf maps are restricted to the vertex sets of highly symmetric polytopes inscribed in the corresponding spheres. For a finite group of unit quaternions, the fibres of a complex Hopf map are the cosets of a cyclic subgroup and the base is the orbit of a single point under a finite rotation group; this gives in a uniform way the classical decompositions of the $24$-cell and of the $600$-cell into squares, hexagons and decagons. For the Gosset polytope, the fibres of the quaternionic Hopf map are ten $24$-cells, which are the orbits of a free action of the binary tetrahedral group already described by Manton, and we exhibit isometries that permute them transitively. We then refine this decomposition into sixty squares. The refinement induced by the right action of a cyclic subgroup of the structure group is regular and is a discrete form of the twistor fibration. The refinement given by one fixed left complex structure on the natural parameter of every fibre is not regular, since it splits the squares into two inequivalent families; if the left complex structure is allowed to vary with the fibre, however, a regular refinement not induced by the structure group also exists. The octonionic case is treated separately, since there is no structure group: for the balanced shell of a finite Moufang loop of unit octonions the fibres are described by Artin's theorem and are permuted transitively by isometries coming from the Moufang identities. The explicit fibres, bases, tables and symmetry statements are checked by an exact-arithmetic script over the rationals and the quadratic fields of the square roots of two and five.
\end{abstract}

\par\smallskip

\section{Introduction and Motivation}\label{sec:intro}

In 1931 two papers appeared that, seen from today, speak about the same object. Dirac showed that the quantum mechanics of an electron allows a magnetic monopole, provided its charge is quantised \cite{Dirac1931}; Hopf showed that there is a map from the three-sphere to the two-sphere that cannot be deformed to a constant map, even though the homotopy groups in lower degree give no hint of it \cite{Hopf1931}. Only decades later it became clear that the Dirac monopole of minimal charge is nothing but the natural connection on the Hopf bundle $S^{1}\hookrightarrow S^{3}\to S^{2}$, and that the Yang--Mills instanton is the natural connection on its quaternionic analogue $S^{3}\hookrightarrow S^{7}\to S^{4}$ \cite{Trautman1977,Ryder1980}. The Hopf fibrations are thus the geometric archetype of a gauge theory: a space of states, a group of internal symmetries acting on it without fixed points, and a quotient that plays the role of physical space-time.

The list of Hopf fibrations is remarkably short. Indeed, there are only three of them with a connected fibre,
\begin{equation}\label{eq:classical-hopf}
   S^{1}\hookrightarrow S^{3}\twoheadrightarrow S^{2},\qquad
   S^{3}\hookrightarrow S^{7}\twoheadrightarrow S^{4},\qquad
   S^{7}\hookrightarrow S^{15}\twoheadrightarrow S^{8},
\end{equation}
and by the celebrated theorem of Adams on the elements of Hopf invariant one there are no others \cite{Adams1960}. The three fibrations correspond to the three non-real division algebras, the complex numbers $\CC$, the quaternions $\HH$ and the octonions $\OO$ \cite{Hopf1935,Baez2002}: in each case the total space is the unit sphere of $A^{2}$, the base is the projective line over $A$ and the fibre is the unit sphere of $A$. In the first two cases the fibre is a group, $\mathrm{U}(1)$ or $\mathrm{SU}(2)$, and the fibration is a principal bundle; in the octonionic case the fibre $S^{7}$ is not a group, and the fibration is a bundle with no structure group acting on the fibres. This is the first manifestation of the non-associativity of $\OO$ that we will meet in this work.

A second classical fact is that the unit spheres of the division algebras host some of the most symmetric polytopes in their dimensions. The $24$ Hurwitz units of $\HH$ are the vertices of the $24$-cell, the $120$ unit icosians are the vertices of the $600$-cell, and the $240$ units of an integral form of $\OO$, the Coxeter--Dickson integers, are the vertices of the Gosset polytope $4_{21}$, i.e.\ the roots of $E_{8}$ \cite{Coxeter1973,ConwaySloane1999,ConwaySmith2003}. Each of these vertex sets is a finite group, or in the octonionic case a finite Moufang loop, and therefore a discrete counterpart of the fibre of a Hopf fibration. It is then very natural to restrict the Hopf maps to these finite sets and to ask how much of the bundle structure survives.

Several answers to this question are scattered in the literature. The decomposition of the $600$-cell into twelve great decagons lying on the fibres of a Hopf fibration, with an icosahedron as the set of base points, is a cornerstone of the theory of geometrical frustration of Sadoc and Mosseri \cite{SadocMosseri1999}, and the decompositions of the $24$-cell and of the $600$-cell into great circles are discussed by Coxeter \cite{Coxeter1973,Coxeter1991}. Altschuler and P\'erez-Garrido used the Hopf maps to give an intuitive construction of the $24$-cell, of $E_{8}$ and of the Barnes--Wall lattice \cite{AltschulerPerezGarrido2006}, but the first explicit discrete Hopf bundles on these polytopes are due to Manton \cite{Manton1987}, who studied connections on them: in Section~3 of his paper the vertices of the $24$-cell form a bundle with cyclic group of order four over the octahedron, and in Section~4 the $240$ vertices of the Gosset polytope, written as pairs of quaternions, are divided by the free right action of the $24$ Hurwitz units into ten fibres, labelled by the ratio $q_{1}q_{2}^{-1}\in\{\infty,0,\pm1,\pm i,\pm j,\pm k\}$. Dixon \cite{Dixon1995} described the same fibration of the inner shell of $E_{8}$, with fibre the inner shell of $D_{4}$ and base the inner shell of $\ZZ^{5}$, together with its octonionic analogue, in which the inner shell of the Barnes--Wall lattice $\Lambda_{16}$ is fibred over the inner shell of $\ZZ^{9}$ with fibre the inner shell of $E_{8}$. The decomposition of the Gosset polytope into ten $24$-cells is also one of the results of our paper \cite{Corradetti2612}, where it is obtained in closed form inside the arithmetic of the integral octonions. Quaternionic descriptions of the root systems $D_{4}$, $F_{4}$ and $H_{4}$, and their interpretation as spinors, are reviewed in \cite{ConwaySmith2003,MoodyPatera1993,Dechant2013}. What is missing, to our knowledge, is a uniform treatment that explains why the complex and quaternionic decompositions exist, that makes clear what replaces the structure group in the octonionic case, and that exhibits the symmetries that survive.

In this work we provide such a treatment. The guiding principle is extremely simple: \emph{when a finite set of unit vectors is invariant under a finite subgroup of the structure group of a Hopf fibration, and each fibre of the set is a single orbit of this subgroup, the Hopf map restricted to the set is the quotient map of a free action}. The complex and quaternionic decompositions mentioned above are of this kind, and in the complex case the shapes of fibres and bases are then forced by the classical description of the finite subgroups of $\mathrm{SU}(2)$ and of their orbits on the two-sphere. More specifically, the contribution of the present work is fourfold.
\begin{enumerate}[leftmargin=1.6em]
\item For every finite group $G$ of unit quaternions and every complex structure on $\HH$, the complex Hopf map partitions $G$ into regular polygons, which are the cosets of the cyclic subgroup of $G$ fixing the complex structure, over a base that is the orbit of a pole of the rotation group $G/\{\pm1\}$ (Proposition~\ref{prop:orbit}). This gives at once the eight decompositions of Table~\ref{tab:orbit}, among which the $24$-cell into six squares or four hexagons and the $600$-cell into thirty squares, twenty hexagons or twelve decagons.
\item We give a short proof, in the language of the cosets of the quaternion group, of the decomposition of the Gosset polytope into ten $24$-cells over the vertices of the $5$-orthoplex, whose fibres are the orbits of a free action of the binary tetrahedral group. This description is due to Manton \cite{Manton1987}, and the decomposition appears also in \cite{Dixon1995,AltschulerPerezGarrido2006,Corradetti2612}; what we add is an explicit set of isometries that preserve the decomposition and permute its ten fibres transitively (Proposition~\ref{prop:gosset}).
\item The refinement of this decomposition into sixty squares induced by the right action of a cyclic subgroup of the structure group is regular, is a discrete form of the twistor fibration $S^{7}\to\CP^{3}\to S^{4}$ and realises the chain of root subsystems $A_{1}\times A_{1}\subset D_{4}\subset E_{8}$ (Proposition~\ref{prop:nested}). The refinement obtained from one fixed left complex structure on the parameter of every fibre is not regular (Remark~\ref{rmk:left-nested}). Being induced by the structure group is however not necessary for regularity: if the left complex structure varies with the fibre, there is a regular refinement that is not congruent to the first one (Proposition~\ref{prop:varying}).
\item The balanced shell $\tfrac{1}{\sqrt2}(U\times U)$ of a finite group $U$ of unit complex numbers or quaternions is a discrete Hopf fibration with structure group $U$ and with fibre and base congruent to $U$ (Proposition~\ref{prop:balanced}). The octonionic shells are treated separately, because the orbit argument is not available for them: if $U$ is a finite Moufang loop of unit octonions, fibre and base are still congruent to $U$, by Artin's theorem, and the decomposition is regular, by the Moufang identities (Proposition~\ref{prop:octonionic}). This covers the shell of $57\,600$ vertices built on the Coxeter--Dickson units. Balanced shells and their Hopf map were introduced in \cite{Corradetti2605}, and here they are placed in the general framework of discrete Hopf decompositions.
\end{enumerate}
The explicit fibres, bases, tables and symmetry statements of the paper are checked by a self-contained script in exact arithmetic, described in Section~\ref{sec:repro}.

\begin{table}[t]
\centering
\renewcommand{\arraystretch}{1.15}
\small
\begin{tabular}{lcccl}
\toprule
algebra $A$ & total space & fibre & base & finite shells on the total space \\
\midrule
$\CC$ & $S^{3}\subset\CC^{2}$ & $S^{1}=\mathrm{U}(1)$ & $\CP^{1}=S^{2}$ & $24$-cell, $600$-cell, binary polyhedral groups \\
$\HH$ & $S^{7}\subset\HH^{2}$ & $S^{3}=\mathrm{SU}(2)$ & $\HP^{1}=S^{4}$ & Gosset polytope $4_{21}$, balanced shells \\
$\OO$ & $S^{15}\subset\OO^{2}$ & $S^{7}$ (no group) & $\OO\mathrm{P}^{1}=S^{8}$ & balanced Moufang shells \\
\bottomrule
\end{tabular}
\caption{\emph{Synoptic table of the three Hopf fibrations in algebraic coordinates and of the finite vertex sets on their total spaces that are studied in this work.}}
\label{tab:classical}
\end{table}

From a theoretical point of view, the interest of these finite decompositions is that they are the simplest examples of discrete bundles in Manton's sense \cite{Manton1987}, and that they carry exactly the symmetries that a lattice gauge theory on such a discrete bundle would retain. From a geometric point of view, they reveal a hidden order in the most symmetric polytopes: the Gosset polytope, for instance, is a union of ten $24$-cells sitting on ten quaternionic lines, each of which is a union of six squares sitting on six complex lines, and the way these lines are arranged is the way the twistor space $\CP^{3}$ sits over the four-sphere \cite{Penrose1967,AHS1978}.

The present work is organized as follows. In Section~\ref{sec:hopf} we review the Hopf maps in the language of composition algebras, single out the action of the structure group, and define discrete Hopf decompositions and discrete Hopf fibrations. In Section~\ref{sec:complex} we prove the orbit principle for finite groups of unit quaternions and apply it to the $24$-cell, to the $600$-cell and to the binary octahedral group. In Section~\ref{sec:gosset} we study the Gosset polytope under the quaternionic Hopf map and its refinements into sixty squares. Section~\ref{sec:balanced} treats balanced shells, first in the associative case and then in the octonionic one. Section~\ref{sec:repro} describes the exact verification. Finally, in Section~\ref{sec:conclusions} we discuss our findings and some open problems.

\section{Hopf Maps over Composition Algebras}\label{sec:hopf}

The three Hopf fibrations \eqref{eq:classical-hopf} admit a uniform algebraic description that does not require any topology and that makes sense on every subset of the total space. In this section we recall this description, we isolate the role of the structure group, which will be the main character of the paper, and we introduce the notions of discrete Hopf decomposition and of discrete Hopf fibration.

\subsection{The Hopf ratio and the projective line}

Throughout the paper $A$ denotes one of the real division algebras $\CC$, $\HH$ or $\OO$, of dimension $d=2,4,8$, with conjugation $x\mapsto\bar x$, norm $\Nm(x)=x\bar x$ and inverse $x^{-1}=\bar x/\Nm(x)$. The norm is multiplicative, i.e.\ $\Nm(xy)=\Nm(x)\Nm(y)$, and the real part of $x\bar y$ is the Euclidean inner product $\langle x,y\rangle$ of $A\simeq\RR^{d}$. The total space of the Hopf fibration is the unit sphere
\begin{equation}\label{eq:total}
   S(A^{2})=\{(x,y)\in A^{2}\,:\,\Nm(x)+\Nm(y)=1\}\simeq S^{2d-1},
\end{equation}
and the base is the projective line $AP^{1}=A\cup\{\infty\}$. In analogy with the complex case, the projection is the \emph{Hopf ratio}
\begin{equation}\label{eq:ratio}
   \rhoA(x,y)=\begin{cases} xy^{-1}, & y\neq 0,\\ \infty, & y=0.\end{cases}
\end{equation}
In order to read the base as a sphere we use the stereographic map $\sigma\colon A\cup\{\infty\}\to S^{d}\subset\RR\oplus A$,
\begin{equation}\label{eq:stereo}
   \sigma(b)=\left(\frac{\Nm(b)-1}{\Nm(b)+1},\,\frac{2b}{\Nm(b)+1}\right),\qquad \sigma(\infty)=(1,0),
\end{equation}
which sends $0$ to the south pole $(-1,0)$ and the unit sphere of $A$ isometrically onto the equator $\{0\}\times S(A)$. It is worth noting that the more familiar quadratic form of the Hopf map, $(x,y)\mapsto(\Nm(x)-\Nm(y),\,2x\bar y)$, coincides with $\sigma\circ\rhoA$ on $S(A^{2})$; the ratio form \eqref{eq:ratio} is more convenient for our purposes, since it makes the symmetries transparent.

The fibre over $b\in A$ is the intersection of $S(A^{2})$ with the real subspace
\begin{equation}\label{eq:line}
   L_{b}=\{(by,y)\,:\,y\in A\},\qquad L_{\infty}=A\oplus 0,
\end{equation}
of dimension $d$, i.e.\ the unit sphere of the $A$-line through $(b,1)$. For $\CC$ and $\HH$ this is immediate, since $xy^{-1}=b$ is equivalent to $x=by$. For the octonions it requires a classical theorem.

\begin{theorem}[Artin]\label{thm:artin}
The subalgebra of $\OO$ generated by any two elements is associative.
\end{theorem}

\noindent A proof can be found in \cite{Schafer1966}. Since the identities $(xy^{-1})y=x$ and $(by)y^{-1}=b$ involve only two elements, they hold in $\OO$, and the description \eqref{eq:line} of the fibres is valid also in the octonionic case \cite{Baez2002,DrayManogue2015}.

\subsection{The structure group and the complex structure of the quaternions}

For $A=\CC$ or $\HH$ the unit sphere $S(A)$ is a group, and it acts on the total space by right diagonal multiplication,
\begin{equation}\label{eq:right-action}
   (x,y)\cdot g=(xg,\,yg),\qquad g\in S(A).
\end{equation}
Since $(xg)(yg)^{-1}=xgg^{-1}y^{-1}=xy^{-1}$, this action preserves the Hopf ratio, and since it is free and transitive on the unit sphere of each line $L_{b}$, the Hopf fibration is a principal bundle with structure group $S(A)$. For $A=\OO$ the identity $(xg)(yg)^{-1}=xy^{-1}$ fails in general, since it involves three elements, and no such action exists.

The complex Hopf map will mostly be applied to subsets of $\HH$, and here one has to be careful about the side on which the scalars act. We identify $\HH$ with $\CC^{2}$ through the splitting
\begin{equation}\label{eq:splitting}
   q=z_{1}+z_{2}\,j,\qquad z_{1},z_{2}\in\CC=\RR+\RR i,
\end{equation}
so that $q=a+bi+cj+dk$ corresponds to $(z_{1},z_{2})=(a+bi,\,c+di)$, and we write $\rhoC(q)=z_{1}z_{2}^{-1}$. For $\lambda\in\CC$ one has $\lambda q=\lambda z_{1}+\lambda z_{2}\,j$, so that the scalar action of $\mathrm{U}(1)$ on $\CC^{2}$ is, in quaternionic terms, the \emph{left} multiplication by unit complex numbers, and the fibres of $\rhoC$ on the unit sphere of $\HH$ are the circles $\mathrm{U}(1)\,q$. On the other hand, right multiplication by a unit quaternion $g=a+b\,j$, with $a,b\in\CC$ and $\Nm(a)+\Nm(b)=1$, gives
\begin{equation}\label{eq:mobius}
   qg=(az_{1}-\bar b z_{2})+(bz_{1}+\bar a z_{2})\,j,\qquad
   \rhoC(qg)=\frac{a\,\rhoC(q)-\bar b}{b\,\rhoC(q)+\bar a},
\end{equation}
i.e.\ right multiplication by $S^{3}=\mathrm{SU}(2)$ acts on the base as a M\"obius transformation, which via $\sigma$ is a rotation of $S^{2}$, and the rotation is trivial exactly for $g=\pm1$. This is the familiar double covering $\mathrm{SU}(2)\to\mathrm{SO}(3)$ in disguise.

\begin{remark}\label{rmk:sides}
Right multiplication by $i$ does \emph{not} preserve the fibres of $\rhoC$. Indeed, $qi=z_{1}i+(-z_{2}i)\,j$, so that $\rhoC(qi)=-\rhoC(q)$, and on the $24$ Hurwitz units the map $q\mapsto qi$ moves sixteen units to a different fibre. The fibres of $\rhoC$ are left cosets of the circle $\mathrm{U}(1)$, and the symmetries of the base come from the right. With a certain abuse of language, one could say that a quaternion carries its internal symmetry on the left and its position on the base on the right.
\end{remark}

Of course, there is nothing special about $i$: for any unit imaginary quaternion $n$ the plane $\CC_{n}=\RR+\RR n$ is a copy of the complex numbers, and choosing a unit imaginary $n'$ orthogonal to $n$ one obtains a splitting $q=z_{1}+z_{2}n'$ with $z_{1},z_{2}\in\CC_{n}$ and a Hopf map $\rho_{n}$ whose fibres are the circles $\{(\cos\theta+n\sin\theta)\,q\}$. Conjugation $q\mapsto hqh^{-1}$ by a unit quaternion $h$ maps the fibres of $\rho_{n}$ onto those of $\rho_{hnh^{-1}}$, so that all these complex structures are equivalent; nevertheless, for a given finite set they give different decompositions, as we shall see in Section~\ref{sec:complex}.

\subsection{Discrete Hopf decompositions}

Let $P\subset S(A^{2})$ be a finite set, for instance the vertex set of a polytope inscribed in the sphere. The Hopf ratio partitions $P$ into the non-empty fibres $P_{b}=P\cap L_{b}$, where $b$ runs over the finite set $B=\rhoA(P)$. This partition always exists and is in general uninteresting: for a random finite set all fibres are points. The interesting cases are those in which the partition inherits the regularity of the classical fibration, and this motivates the following definitions.

\begin{definition}\label{def:regular}
The \emph{Hopf decomposition} of a finite set $P\subset S(A^{2})$ is the partition $P=\bigsqcup_{b\in B}P_{b}$ by the fibres of $\rhoA$. It is \emph{regular} if all fibres are congruent, the set $\sigma(B)$ is the vertex set of a polytope, and there is a group of isometries of $\RR^{2d}$ preserving $P$ and the partition and acting transitively on the fibres.
\end{definition}

\noindent In the associative cases the most rigid situation is the one in which the fibres are the orbits of a finite piece of the structure group.

\begin{definition}\label{def:fibration}
Let $A=\CC$ or $\HH$. A Hopf decomposition of $P$ is a \emph{discrete Hopf fibration} with structure group $F$ if $F\subset S(A)$ is a finite subgroup such that the action \eqref{eq:right-action} of $F$ preserves $P$ and every fibre $P_{b}$ is a single $F$-orbit.
\end{definition}

\noindent Since the action \eqref{eq:right-action} is free, in a discrete Hopf fibration all fibres have $|F|$ elements and $|P|=|B|\cdot|F|$, which is a discrete counterpart of the local triviality of a principal bundle. This is exactly the setting of Manton's discrete bundles \cite{Manton1987}. In the octonionic case Definition~\ref{def:fibration} is meaningless, because there is no structure group, and we will content ourselves with Definition~\ref{def:regular}.

\section{Complex Hopf Decompositions of Four-Dimensional Polytopes}\label{sec:complex}

The finite subgroups of the unit quaternions are classical: besides the cyclic and binary dihedral groups, there are the binary tetrahedral group $\twoT$ of order $24$, the binary octahedral group $\twoO$ of order $48$ and the binary icosahedral group $\twoI$ of order $120$, which double cover the rotation groups $T\simeq A_{4}$, $O\simeq S_{4}$ and $I\simeq A_{5}$ of the Platonic solids \cite{Coxeter1973,ConwaySmith2003}. As sets of points of $S^{3}$, $\twoT$ is the vertex set of the $24$-cell and $\twoI$ the vertex set of the $600$-cell, while $\twoO$ is the union of a $24$-cell and of its dual. In this section we show that the restriction of a complex Hopf map to any of these groups is an orbit map, and we derive the shapes of the fibres and of the base from this single observation.

\subsection{The orbit principle}

Let $G\subset S^{3}$ be a finite group of unit quaternions containing $-1$ and let $C=G\cap\mathrm{U}(1)$ be the subgroup of the elements of $G$ lying on the complex line $\CC=\RR+\RR i$. Since $C$ is a finite subgroup of the circle, it is cyclic, of even order $m$, generated by $u=\cos(2\pi/m)+i\sin(2\pi/m)$. We are now ready to state the main structural result of this section.

\begin{proposition}\label{prop:orbit}
Let $G$ and $C$ be as above and let $\rhoC$ be the complex Hopf map of the splitting \eqref{eq:splitting}. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item the fibres of $\rhoC$ on $G$ are the cosets $Cg$, $g\in G$; each of them is a regular $m$-gon inscribed in the great circle $\mathrm{U}(1)g$, and it coincides with the intersection of $G$ with the real plane spanned by $g$ and $ig$;
\item the base is the orbit $B=\{M_{g}(\infty)\,:\,g\in G\}$ of the point $\infty$ under the M\"obius transformations \eqref{eq:mobius}, it has $|G|/m$ elements, and $\sigma(B)$ is the orbit of the north pole under the rotation group $\bar G=G/\{\pm1\}$, whose stabiliser is the cyclic group $C/\{\pm1\}$ of order $m/2$;
\item the Hopf decomposition of $G$ is regular, and it is a discrete Hopf fibration with structure group $C$.
\end{enumerate}
\end{proposition}

\noindent\emph{Proof.}
Two unit quaternions $g,h$ have the same Hopf ratio if and only if they lie on the same circle $\mathrm{U}(1)g$, i.e.\ if and only if $hg^{-1}\in\mathrm{U}(1)$. If $g,h\in G$, then $hg^{-1}\in G\cap\mathrm{U}(1)=C$, and therefore the fibre through $g$ is the coset $Cg$. The map $\lambda\mapsto\lambda g$ is an isometry of $\HH$ that sends the unit circle of $\CC$ onto the great circle $\mathrm{U}(1)g$, which lies in the plane spanned by $g$ and $ig$, and it sends the regular $m$-gon $C$ onto $Cg$. Moreover, every element of $G$ lying on that plane lies on $\mathrm{U}(1)g$, hence in $Cg$, which proves (i).

For (ii) we note that $\rhoC(1)=\infty$, since $1$ corresponds to $(z_{1},z_{2})=(1,0)$, and that by \eqref{eq:mobius} we have $\rhoC(g)=\rhoC(1\cdot g)=M_{g}(\infty)$. The stabiliser of $\infty$ is the set of $g\in G$ with $\rhoC(g)=\infty$, i.e.\ with $z_{2}=0$, which is $C$, so that $|B|=|G|/|C|$. Since $M_{g}$ is the identity exactly for $g=\pm1$, the group $G$ acts on $S^{2}$ through the rotation group $\bar G$, in which the stabiliser of the north pole $\sigma(\infty)$ is $C/\{\pm1\}$.

Finally, right multiplication by $h\in G$ is an isometry of $\HH$ that preserves $G$ and maps the coset $Cg$ onto the coset $Cgh$, so that $G$ acts transitively on the fibres by isometries. The left multiplication by $C$, which is the restriction to $C$ of the scalar action of $\mathrm{U}(1)$ on $\CC^{2}$, preserves $G$ and has the fibres as orbits. Together with (i) and (ii), this proves (iii). \hfill$\square$

\medskip
It is worth stressing the economy of this argument: no coordinate computation is needed, and the whole content of the decomposition is in the pair of subgroups $C\subset G$. The shape of the base is then a matter of classical geometry. Indeed, the north pole is fixed by a rotation of order $m/2$ of $\bar G$ and by no other rotation, so it is a pole of an axis of order $k=m/2$, and the orbits of such poles are the vertex sets of the Platonic and Archimedean solids recalled in Table~\ref{tab:orbit} \cite{Coxeter1973}. The case $k=1$, in which $C=\{\pm1\}$ and the fibres are antipodal pairs, is degenerate and will not concern us. By the remark at the end of Section~\ref{sec:hopf}, replacing $i$ by a unit imaginary quaternion $n$ amounts to replacing $G$ by a conjugate group, so that Proposition~\ref{prop:orbit} holds verbatim for every complex structure $\rho_{n}$, with $C=G\cap\CC_{n}$.

\begin{table}[t]
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{llccccl}
\toprule
group $G$ & polytope & axis of $\bar G$ & $m=|C|$ & fibre & $|B|$ & base $\sigma(B)$ \\
\midrule
$\twoT$ & $24$-cell & $2$-fold & $4$ & square & $6$ & octahedron \\
$\twoT$ & $24$-cell & $3$-fold & $6$ & hexagon & $4$ & tetrahedron \\
$\twoO$ & $24$-cell $\cup$ dual & $4$-fold & $8$ & octagon & $6$ & octahedron \\
$\twoO$ & $24$-cell $\cup$ dual & $3$-fold & $6$ & hexagon & $8$ & cube \\
$\twoO$ & $24$-cell $\cup$ dual & $2$-fold & $4$ & square & $12$ & cuboctahedron \\
$\twoI$ & $600$-cell & $5$-fold & $10$ & decagon & $12$ & icosahedron \\
$\twoI$ & $600$-cell & $3$-fold & $6$ & hexagon & $20$ & dodecahedron \\
$\twoI$ & $600$-cell & $2$-fold & $4$ & square & $30$ & icosidodecahedron \\
\bottomrule
\end{tabular}
\caption{\emph{Synoptic table of the complex Hopf decompositions of the binary polyhedral groups given by Proposition~\ref{prop:orbit}, for a complex structure along an axis of order $k=m/2$ of the rotation group $\bar G$. The fibres are the cosets of the cyclic group $C$ of order $m$, and the base is the orbit of the poles of the chosen axes.}}
\label{tab:orbit}
\end{table}

\begin{remark}\label{rmk:roots}
The groups $\twoT$, $\twoO$ and $\twoI$, rescaled, are the root systems $D_{4}$, $F_{4}$ and $H_{4}$ with all roots normalised to unit length \cite{ConwaySmith2003,Dechant2013}. By (i) of Proposition~\ref{prop:orbit} every fibre is the intersection of the root system with a plane, hence a root subsystem of rank two; with normalised roots, the squares, hexagons, octagons and decagons of Table~\ref{tab:orbit} are the root systems $A_{1}\times A_{1}$, $A_{2}$, $B_{2}$ and $H_{2}$. Each complex Hopf decomposition of Table~\ref{tab:orbit} is therefore a partition of a rank-four root system into mutually isoclinic rank-two subsystems.
\end{remark}

\subsection{The 24-cell}

Let us now look more closely at the simplest case, the $24$-cell, realised as the Hurwitz units
\begin{equation}\label{eq:hurwitz}
   \twoT=\{\pm1,\pm i,\pm j,\pm k\}\cup\left\{\tfrac12(\pm1\pm i\pm j\pm k)\right\}.
\end{equation}
For the complex structure given by $i$, the cyclic group is $C=\{\pm1,\pm i\}$ and Proposition~\ref{prop:orbit} gives six squares over the vertices of an octahedron; this is the discrete $\mathrm{U}(1)$ bundle of \cite[Section~3]{Manton1987}. The eight integer units split according to $\pm1,\pm i\mapsto\infty$ and $\pm j,\pm k\mapsto0$. For the sixteen half-integer units, writing $j+k=(1+i)j$ and $j-k=(1-i)j$, both coordinates $z_{1}$ and $z_{2}$ belong to $\tfrac12\{\pm1\pm i\}$, and the ratios are collected in Table~\ref{tab:ratios}. Every value in $\{\pm1,\pm i\}$ is attained exactly four times, and reading the table one finds the six fibres
{\small\begin{equation}\label{eq:24cell-fibres}
\begin{aligned}
   \rhoC^{-1}(\infty)&=\{\pm1,\,\pm i\}, & \rhoC^{-1}(1)&=\tfrac12\{\pm(1+i+j+k),\,\pm(1-i+j-k)\},\\
   \rhoC^{-1}(0)&=\{\pm j,\,\pm k\}, & \rhoC^{-1}(-1)&=\tfrac12\{\pm(1+i-j-k),\,\pm(1-i-j+k)\},\\
   \rhoC^{-1}(i)&=\tfrac12\{\pm(1+i+j-k),\,\pm(1-i-j-k)\},\ \ & \rhoC^{-1}(-i)&=\tfrac12\{\pm(1+i-j+k),\,\pm(1-i+j+k)\}.
\end{aligned}
\end{equation}}
In accordance with Proposition~\ref{prop:orbit}, each fibre is a left coset of $C$; for instance $\rhoC^{-1}(1)=C\cdot\tfrac12(1+i+j+k)$, since $i\cdot\tfrac12(1+i+j+k)=\tfrac12(-1+i-j+k)$. By contrast, $\tfrac12(1+i+j+k)\cdot i=\tfrac12(-1+i+j-k)$ lies in the fibre over $-1$, as predicted by Remark~\ref{rmk:sides}.

\begin{table}[t]
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{c|cccc}
$z_{2}\backslash z_{1}$ & $\tfrac{1+i}{2}$ & $\tfrac{1-i}{2}$ & $\tfrac{-1+i}{2}$ & $\tfrac{-1-i}{2}$ \\
\hline
$\tfrac{1+i}{2}$  & $1$  & $-i$ & $i$  & $-1$ \\
$\tfrac{1-i}{2}$  & $i$  & $1$  & $-1$ & $-i$ \\
$\tfrac{-1+i}{2}$ & $-i$ & $-1$ & $1$  & $i$  \\
$\tfrac{-1-i}{2}$ & $-1$ & $i$  & $-i$ & $1$  \\
\end{tabular}
\caption{\emph{This table summarizes the Hopf ratios $z_{1}z_{2}^{-1}$ of the sixteen half-integer Hurwitz units $q=z_{1}+z_{2}j$. Every value in $\{\pm1,\pm i\}$ is attained exactly four times.}}
\label{tab:ratios}
\end{table}

The stereographic images of the six base values are $\sigma(\infty)=(1,0,0)$, $\sigma(0)=(-1,0,0)$, $\sigma(\pm1)=(0,\pm1,0)$ and $\sigma(\pm i)=(0,0,\pm1)$, i.e.\ the six vertices of the regular octahedron, which is the $3$-orthoplex. Choosing instead the complex structure along the $3$-fold axis $n=(i+j+k)/\sqrt3$, the cyclic group becomes $C=\{\pm1,\pm\tfrac12(1+i+j+k),\pm\tfrac12(1-i-j-k)\}$ of order six, and the $24$-cell splits into four regular hexagons over the vertices of a regular tetrahedron. It is quite remarkable that the self-dual $24$-cell admits two Hopf decompositions so different in appearance, one over the self-dual octahedron and one over the self-dual tetrahedron: in both cases, the fibres are the great circles of the $24$-cell through the vertices of a root subsystem $A_{1}\times A_{1}$, or $A_{2}$, of $D_{4}$.

\subsection{The 600-cell and the binary octahedral group}

The $600$-cell is realised by the $120$ unit icosians, which with $\varphi=\tfrac12(1+\sqrt5)$ are the $24$ Hurwitz units \eqref{eq:hurwitz} together with the $96$ quaternions obtained from $\tfrac12(0,\pm1,\pm\varphi,\pm\varphi^{-1})$ by an even permutation of the coordinates with respect to the basis $1,i,j,k$ \cite{ConwaySloane1999,MoodyPatera1993}. The rotation group $\bar G=A_{5}$ has axes of order $2$, $3$ and $5$, and Proposition~\ref{prop:orbit} therefore gives three Hopf decompositions of the $600$-cell, into thirty squares, twenty hexagons and twelve decagons, over the vertex sets of the icosidodecahedron, of the dodecahedron and of the icosahedron respectively. For the complex structure given by $i$, which lies on a $2$-fold axis, one obtains the thirty squares $\{\pm g,\pm ig\}$; six of them are the squares \eqref{eq:24cell-fibres} of the inscribed $24$-cell, and the remaining twenty-four are made of icosians involving the golden ratio. For the complex structure along the $5$-fold axis of
\begin{equation}\label{eq:u5}
   u=\tfrac12\left(\varphi+i+\varphi^{-1}j\right)\in\twoI,
\end{equation}
whose real part is $\cos(\pi/5)$, the fibres are the twelve decagons $\{u^{s}g\,:\,0\le s<10\}$: this is the celebrated decomposition of the $600$-cell into twelve Clifford-parallel great decagons of Sadoc and Mosseri \cite{SadocMosseri1999}, here obtained in one line. By Remark~\ref{rmk:roots}, each decagon is a copy of the non-crystallographic root system $H_{2}$ inside $H_{4}$.

The binary octahedral group $\twoO$ consists of $\twoT$ together with the $24$ elements $\tfrac{1}{\sqrt2}(\pm e\pm e')$, where $e\neq e'$ run over $\{1,i,j,k\}$. Its rotation group $O$ has axes of order $4$, $3$ and $2$, and the corresponding decompositions into six octagons, eight hexagons and twelve squares are listed in Table~\ref{tab:orbit}; in the first one the complex structure is given by $i$ itself, which now lies on a $4$-fold axis, and the cyclic group $C$ consists of the eight elements $\pm1$, $\pm i$, $\tfrac1{\sqrt2}(\pm1\pm i)$.

\begin{remark}\label{rmk:dense}
The three decompositions of the $600$-cell are not merely a curiosity of the icosahedral group. Since the base is an orbit of $\bar G$, the number of fibres equals the number of poles of the chosen kind, and the product formula $|G|=|B|\cdot m$ becomes the classical orbit counting for the poles of a finite rotation group, $|\bar G|=k\cdot|\bar G\,p|$ for a pole $p$ of order $k$ \cite{Coxeter1973}. In this sense, Proposition~\ref{prop:orbit} is a quaternionic lift of the classification of the finite rotation groups of the sphere.
\end{remark}

\section{The Gosset Polytope and the Quaternionic Hopf Map}\label{sec:gosset}

We now move one step up in the sequence \eqref{eq:classical-hopf}, from the complex to the quaternionic Hopf fibration, and from four to eight dimensions. The natural finite shell is now the root system of $E_{8}$, whose $240$ vectors are the vertices of the Gosset polytope $4_{21}$ \cite{Coxeter1973,ConwaySloane1999}. In analogy with the four-dimensional case, where the polytopes were themselves groups, the relevant structure is a free action of a finite subgroup of the structure group $\mathrm{SU}(2)$, namely of the binary tetrahedral group. This action, its ten orbits on the $240$ vertices and the ten values of the invariant that labels them were found by Manton \cite[Section~4]{Manton1987}, and the corresponding fibration of the inner shell of $E_{8}$ over the inner shell of $\ZZ^{5}$, with fibre the inner shell of $D_{4}$, was described by Dixon \cite{Dixon1995}.

\subsection{The ten 24-cells}

We use the even coordinate system of $E_{8}$,
\begin{equation}\label{eq:E8}
   \Phi=\{\pm e_{a}\pm e_{b}\,:\,1\le a<b\le8\}\ \cup\ \Bigl\{\tfrac12\textstyle\sum_{a=1}^{8}\varepsilon_{a}e_{a}\,:\,\varepsilon_{a}=\pm1,\ \prod_{a}\varepsilon_{a}=1\Bigr\},
\end{equation}
with $112+128=240$ roots of norm $2$, and we identify $\RR^{8}$ with $\HH^{2}$ by
\begin{equation}\label{eq:R8H2}
   (r_{1},\dots,r_{8})\longmapsto(x,y)=\left(r_{1}+r_{2}i+r_{3}j+r_{4}k,\ r_{5}+r_{6}i+r_{7}j+r_{8}k\right).
\end{equation}
Since the quaternionic Hopf ratio is invariant under rescaling, we can apply $\rhoH$ to $\Phi$ without normalising the roots to unit length. A preliminary observation will make the whole analysis transparent. Right multiplication of a half-integer quaternion $\tfrac12(\varepsilon_{0}+\varepsilon_{1}i+\varepsilon_{2}j+\varepsilon_{3}k)$ by $i$, $j$ or $k$ permutes its coordinates and changes exactly two signs; therefore the eight half-integer Hurwitz units with an even number of minus signs form a coset of the quaternion group $Q_{8}=\{\pm1,\pm i,\pm j,\pm k\}$ in $\twoT$, and so do the eight with an odd number of minus signs. In other words, $\twoT/Q_{8}$ is cyclic of order three and the parity of the number of minus signs distinguishes the two non-trivial cosets. The parity condition in \eqref{eq:E8} then states that a half-integer vector $(x,y)$ with $x,y\in\twoT$ is a root if and only if $x$ and $y$ lie in the same coset of $Q_{8}$, i.e.\ if and only if $xy^{-1}\in Q_{8}$.

We collect these facts in the following proposition, with a proof based on the coset description above, and we add in (iv) the symmetries that will be needed later. The decomposition into ten $24$-cells is also proved, in different coordinates, in \cite{Corradetti2612}.

\begin{proposition}\label{prop:gosset}
The binary tetrahedral group $\twoT$ acts freely on $\Phi$ by right diagonal multiplication, and $\Phi$ is the disjoint union of the ten orbits
\begin{equation}\label{eq:ten-orbits}
   \bigl((1+i),0\bigr)\cdot\twoT,\qquad \bigl(0,(1+i)\bigr)\cdot\twoT,\qquad (w,1)\cdot\twoT,\quad w\in Q_{8},
\end{equation}
which are the fibres of $\rhoH$ over $\infty$, $0$ and $w$. Consequently:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item the Hopf decomposition of the Gosset polytope is a discrete Hopf fibration with structure group $\twoT$, ten fibres and $240=10\times24$;
\item each fibre is a $24$-cell of edge $\sqrt2$, and it is the intersection $\Phi\cap L_{b}$ of $\Phi$ with a quaternionic line, i.e.\ a root subsystem of type $D_{4}$;
\item the base $\{\infty,0,\pm1,\pm i,\pm j,\pm k\}$ is sent by $\sigma$ onto the ten vertices of the $5$-orthoplex;
\item the decomposition is regular: the isometries
\begin{equation}\label{eq:symm}
   \begin{gathered}
   L_{v}(x,y)=(vx,y),\ v\in Q_{8},\qquad S(x,y)=(y,x),\\
   M(x,y)=\bigl((1+i)^{-1}(x+y),\,(1+i)^{-1}(x-y)\bigr)
   \end{gathered}
\end{equation}
preserve $\Phi$ and act transitively on the ten fibres.
\end{enumerate}
\end{proposition}

\noindent\emph{Proof.}
First of all, the ten sets \eqref{eq:ten-orbits} consist of roots. Indeed, $(1+i)\twoT$ is the set of the $24$ Hurwitz integers of norm $2$, i.e.\ of the vectors $\pm e_{a}\pm e_{b}$ with $a,b\le4$; for instance $(1+i)\cdot\tfrac12(1+i+j+k)=i+k$. For $w\in Q_{8}$ and $g\in Q_{8}$ the pair $(wg,g)$ is an integer root $\pm e_{a}\pm e_{b}$ with $a\le4<b$, while for $g$ half-integer the elements $wg$ and $g$ are half-integer units in the same coset of $Q_{8}$, so that $(wg,g)$ satisfies the parity condition. The Hopf ratios of the ten sets are respectively $\infty$, $0$ and $(wg)g^{-1}=w$, so that the sets are pairwise disjoint. Since the action \eqref{eq:right-action} is free, each set has $24$ elements, and since $10\times24=240=|\Phi|$, the ten sets exhaust $\Phi$. In particular $\Phi$ is invariant under the right action of $\twoT$, and the ten orbits are the fibres of $\rhoH$, which proves (i).

For (ii), the map $g\mapsto(wg,g)$ is $\sqrt2$ times an isometry from the unit sphere of $\HH$ to $L_{w}$, and the orbits of $(1+i,0)$ and $(0,1+i)$ are the root system $D_{4}$ of the first and of the second factor, so that every fibre is a $24$-cell of edge $\sqrt2$. Since every root lying on $L_{b}$ has Hopf ratio $b$, the fibre is the whole intersection $\Phi\cap L_{b}$; it is well known that the intersection of a root system with a subspace is a root subsystem \cite{Humphreys1990}, and a simply laced root system of rank four with $24$ roots is of type $D_{4}$. Statement (iii) follows from \eqref{eq:stereo}: the points $\infty$ and $0$ go to the poles $(\pm1,0)$, while the eight unit quaternions $\pm1,\pm i,\pm j,\pm k$ go to the vectors $(0,\pm e)$ of the equator.

Finally, all the maps \eqref{eq:symm} are isometries, as $\Nm(x+y)+\Nm(x-y)=2\Nm(x)+2\Nm(y)$ and $\Nm\bigl((1+i)^{-1}\bigr)=\tfrac12$, and all of them act on the left, so that they commute with the right action of $\twoT$. To show that they preserve $\Phi$ it is then sufficient to check the ten representatives \eqref{eq:ten-orbits}. The map $L_{v}$ sends $(w,1)$ to $(vw,1)$, the vector $(1+i,0)$ to $(v(1+i),0)$, which is again a Hurwitz integer of norm two, and fixes $(0,1+i)$. The swap $S$ sends $(w,1)$ to $(1,w)=(w^{-1},1)\cdot w$ and exchanges the first two representatives. The map $M$ sends $(1+i,0)$ to $(1,1)$, $(0,1+i)$ to $(1,-1)$, $(\pm1,1)$ to $(1-i,0)$ and $(0,-(1-i))$, $(i,1)$ to $(1,i)$ and $(-i,1)$ to $(-i,-1)$, while for $w\in\{\pm j,\pm k\}$ it sends $(w,1)$ to a pair of half-integer units in the same coset of $Q_{8}$; for instance $(j,1)$ goes to $\bigl(\tfrac12(1-i+j-k),\,\tfrac12(-1+i+j-k)\bigr)$. All of these are roots. On the base, $L_{v}$ acts as $w\mapsto vw$, which is transitive on $Q_{8}$, $S$ exchanges $\infty$ and $0$, and $M$ sends $\infty$ to $1$; hence the group generated by \eqref{eq:symm} is transitive on the ten fibres. \hfill$\square$

\medskip
In the language of Definition~\ref{def:fibration}, statement (i) says that the discrete $\mathrm{SU}(2)$ bundle of \cite[Section~4]{Manton1987} is the whole Hopf decomposition of the Gosset polytope. The Hopf maps were also used to build $E_{8}$ out of copies of the $24$-cell in \cite{Dixon1995,AltschulerPerezGarrido2006}. What Proposition~\ref{prop:gosset} adds to these works is the coset argument and the explicit isometries \eqref{eq:symm}, which show that the ten fibres are all equivalent. The group generated by the maps \eqref{eq:symm} together with the right and left diagonal multiplications by $\twoT$ has order $23\,040$; whether it is the full stabiliser of the partition in the Weyl group $W(E_{8})$ is a question we leave open. For comparison, $E_{8}$ contains exactly $3150$ root subsystems of type $D_{4}$, so that the stabiliser in $W(E_{8})$ of a single fibre has order $|W(E_{8})|/3150=221\,184$.

\subsection{Refinements into sixty squares and the twistor fibration}

Each fibre of Proposition~\ref{prop:gosset} is a $24$-cell, and the $24$-cell admits the complex Hopf decomposition into six squares of Section~\ref{sec:complex}. It is therefore tempting to refine the partition of $\Phi$ into $10\times6=60$ squares. The question is \emph{which} complex Hopf map should be used inside each fibre. The structure group provides a natural answer: the circle $\mathrm{U}(1)=\{\cos\theta+i\sin\theta\}$ is a subgroup of $\mathrm{SU}(2)$, and the quotient of $S^{7}$ by its right diagonal action is the complex projective space $\CP^{3}$. The sequence of quotients
\begin{equation}\label{eq:twistor}
   S^{7}\longrightarrow\CP^{3}=S^{7}/\mathrm{U}(1)\longrightarrow\HP^{1}=S^{7}/\mathrm{SU}(2)\simeq S^{4}
\end{equation}
is the twistor fibration of the four-sphere, whose fibres $\mathrm{SU}(2)/\mathrm{U}(1)\simeq\CP^{1}$ are the twistor lines \cite{Penrose1967,AHS1978}. In the discrete setting, the cyclic group $C_{4}=\{\pm1,\pm i\}\subset\twoT$ acts freely on $\Phi$ on the right, and this gives the following refinement.

\begin{proposition}\label{prop:nested}
The orbits of the right diagonal action of $C_{4}=\{\pm1,\pm i\}$ on $\Phi$ are sixty squares $\{r,ri,-r,-ri\}$, each contained in a fibre of $\rhoH$. Inside the fibre over $b$, whose elements are $(bg,g)$, or $((1+i)g,0)$ for $b=\infty$, with $g\in\twoT$, the six squares correspond to the six cosets $gC_{4}$ and to the six values of the Hopf map $\rho_{\CC}^{\mathrm{r}}$ of the splitting $g=w_{1}+j\,w_{2}$, which form an octahedron. Moreover:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item each square is the intersection of $\Phi$ with a plane, i.e.\ a root subsystem $A_{1}\times A_{1}$, so that the decomposition $240=10\times6\times4$ realises the chain $A_{1}\times A_{1}\subset D_{4}\subset E_{8}$;
\item the decomposition into sixty squares is regular: the maps \eqref{eq:symm}, the left diagonal multiplications $(x,y)\mapsto(hx,hy)$ with $h\in\twoT$ and the right diagonal multiplications by $Q_{8}$ preserve the sixty squares and act transitively on them.
\end{enumerate}
\end{proposition}

\noindent\emph{Proof.}
Since $r\cdot i$ is orthogonal to $r$ for every non-zero $r\in\HH^{2}$, as $\Re\bigl(x\,\overline{xi}\bigr)+\Re\bigl(y\,\overline{yi}\bigr)=\Re(\bar\imath)\bigl(\Nm(x)+\Nm(y)\bigr)=0$, each orbit is a square, and the action is free because the action of $\twoT$ is. The right action preserves $\rhoH$, so each square lies in a fibre, and in the fibre over $b$ the square through $(bg,g)$ is $\{(bg\lambda,g\lambda)\,:\,\lambda\in C_{4}\}$, which corresponds to the coset $gC_{4}$. Writing $g=w_{1}+j\,w_{2}$ with $w_{1},w_{2}\in\CC$, the right multiplication by $\lambda\in\CC$ is the scalar multiplication of $(w_{1},w_{2})$, so that the cosets $gC_{4}$ are the fibres of $\rho_{\CC}^{\mathrm{r}}(g)=w_{1}w_{2}^{-1}$ on $\twoT$, and the mirror image of Proposition~\ref{prop:orbit}, with left and right exchanged, shows that their base is an octahedron. The same argument applies to the fibre over $\infty$, since the left multiplication by $1+i$ commutes with the right action of $C_{4}$.

For (i), a plane containing a square $\{\pm r,\pm ri\}$ of roots of norm $2$ cannot contain any other root: by the classification of the root systems of rank two, a simply laced one containing two orthogonal roots is of type $A_{1}\times A_{1}$. For (ii), all the maps in the statement are isometries preserving $\Phi$ (for the left diagonal multiplication this follows from the fact that $hwh^{-1}\in Q_{8}$ for $w\in Q_{8}$ and that $h(1+i)\twoT=(1+i)\twoT$); those acting on the left commute with the right action of $C_{4}$ and therefore permute its orbits, while the right multiplication by $v\in Q_{8}$ maps $rC_{4}$ onto $rvC_{4}=rC_{4}v$, because $Q_{8}$ normalises $C_{4}$. The left diagonal action of $\twoT$ fixes the fibre over $1$ and permutes transitively its six squares, which correspond to the cosets $gC_{4}$, and by Proposition~\ref{prop:gosset} the maps \eqref{eq:symm} are transitive on the fibres. Hence the sixty squares form a single orbit. \hfill$\square$

\medskip
The group generated by the symmetries listed in (ii) has order $7680$ and acts transitively on the sixty squares. The sixty squares are thus a discrete image of the twistor space $\CP^{3}$: they correspond to sixty points of $\CP^{3}$, which lie six by six on ten twistor lines over the ten vertices of the $5$-orthoplex, and on each twistor line $\CP^{1}\simeq S^{2}$ the six points form a regular octahedron. We cannot help but observe that the same octahedron appears twice in this picture, as the base of the complex Hopf decomposition of a single $24$-cell and as the configuration of the six points on a twistor line.

\begin{remark}\label{rmk:left-nested}
One could be tempted to refine the decomposition of Proposition~\ref{prop:gosset} by applying, inside each fibre, the complex Hopf map $\rhoC$ of Section~\ref{sec:complex} to the parameter $g$ defined by the representatives \eqref{eq:ten-orbits}, i.e.\ by using in all the fibres the cosets $C_{4}g$ instead of the cosets $gC_{4}$. This also gives sixty squares, but the resulting decomposition is \emph{not} regular. Indeed, for each square $s$ consider the multiset, over the other fifty-nine squares $t$, of the multisets of the sixteen inner products between the vertices of $s$ and those of $t$. This is an invariant of $s$ under every isometry preserving $\Phi$ and the partition, and it takes one value on the twelve squares lying in the fibres over $\infty$ and $0$ and another value on the remaining forty-eight.
\end{remark}

The failure described in Remark~\ref{rmk:left-nested} depends on the choice of the same left complex structure in all the fibres. If we allow it to vary, we can restore the regularity without using the structure group.

\begin{proposition}\label{prop:varying}
For $b$ in the base of Proposition~\ref{prop:gosset} let $n_{b}=i$ if $b\in\{\infty,0,\pm1,\pm j\}$ and $n_{b}=j$ if $b\in\{\pm i,\pm k\}$, and let $r_{b}$ be the representatives \eqref{eq:ten-orbits}. The sixty squares
\begin{equation}\label{eq:varying}
   \bigl\{\pm r_{b}\cdot g,\ \pm r_{b}\cdot(n_{b}g)\bigr\},\qquad g\in\twoT,
\end{equation}
form a partition of $\Phi$ that refines the ten fibres of $\rhoH$ and is regular: the right diagonal multiplications by $\twoT$, the map $L_{-1}$ and the map $L_{j}\circ M$ preserve it and act transitively on its squares. No isometry preserving $\Phi$ maps it onto the partition of Proposition~\ref{prop:nested}.
\end{proposition}

\noindent\emph{Proof.}
In the fibre over $b$ the squares \eqref{eq:varying} correspond to the six cosets $\{\pm1,\pm n_{b}\}g$, so that they form a partition that refines the fibres. The right action of $\twoT$ permutes these cosets transitively. Let now $T$ be $L_{-1}$ or $L_{j}\circ M$. By Proposition~\ref{prop:gosset}, $T$ is an isometry that preserves $\Phi$ and commutes with the right action of $\twoT$, so that $T(r_{b})=r_{T(b)}\cdot t_{b}$ for some $t_{b}\in\twoT$ and
\begin{equation*}
   T(r_{b}\cdot g)=r_{T(b)}\cdot(t_{b}g),\qquad T\bigl(r_{b}\cdot(n_{b}g)\bigr)=r_{T(b)}\cdot\bigl((t_{b}n_{b}t_{b}^{-1})\,t_{b}g\bigr).
\end{equation*}
Therefore $T$ preserves the partition if and only if $t_{b}n_{b}t_{b}^{-1}=\pm n_{T(b)}$ for every $b$. For $T=L_{-1}$ the base points $\infty$ and $0$ are fixed, the others change sign, and $t_{b}=\pm1$, so that the condition holds because $n_{-b}=n_{b}$. For $T=L_{j}\circ M$ the action on the base consists of the two cycles
\begin{equation*}
   \infty\to j\to i\to k\to1\to\infty,\qquad 0\to-j\to-i\to-k\to-1\to0,
\end{equation*}
and the elements $t_{b}$, in the same order, are
\begin{equation*}
\begin{gathered}
   1,\quad \tfrac12(-1+i+j-k),\quad i,\quad \tfrac12(-1+i+j+k),\quad j;\\
   -1,\quad \tfrac12(-1+i-j+k),\quad -1,\quad \tfrac12(-1+i-j-k),\quad i.
\end{gathered}
\end{equation*}
The four half-integer elements conjugate $i$ to $\pm j$ for $b=\pm j$ and $j$ to $\pm i$ for $b=\pm k$, while the other six conjugate $n_{b}$ to $\pm n_{b}$, and the condition is again satisfied. The two cycles are exchanged by $L_{-1}$ at the points $\pm1,\pm i,\pm j,\pm k$, so that the ten fibres are permuted transitively, and with the right action of $\twoT$ the sixty squares form a single orbit.

For the last statement we use the inner products. Two squares of a partition are orthogonal if all the inner products between their vertices vanish. A direct count shows that a square of \eqref{eq:varying} is orthogonal to $11$ of the other squares, while a square of Proposition~\ref{prop:nested} is orthogonal to $15$ of the other squares. \hfill$\square$

\medskip
Hence the compatibility with the structure group is sufficient for the regularity of the refinement, but it is not necessary, and what distinguishes the refinement of Proposition~\ref{prop:nested} is not the regularity alone, but the fact that its squares are the orbits of a subgroup of the structure group, just as in the smooth fibration \eqref{eq:twistor}. We do not attempt here a classification of all the regular refinements into sixty squares.

To make the nested decomposition concrete, we record in Table~\ref{tab:samples} the outer and inner base values of a few roots, where the inner base value is $\rho_{\CC}^{\mathrm{r}}$ of the second quaternionic coordinate, or of the first one in the fibre over $\infty$.

\begin{table}[t]
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{lcc}
\toprule
root $r$ & $\rhoH(r)$ & $\rho_{\CC}^{\mathrm{r}}$ of the parameter \\
\midrule
$e_{1}+e_{2}$ & $\infty$ & $\infty$ \\
$e_{1}+e_{5}$ & $1$ & $\infty$ \\
$e_{1}-e_{5}$ & $-1$ & $\infty$ \\
$e_{2}+e_{6}$ & $1$ & $\infty$ \\
$\tfrac12(1,1,1,1,1,1,1,1)$ & $1$ & $i$ \\
$\tfrac12(1,-1,1,-1,1,-1,1,-1)$ & $1$ & $-i$ \\
$\tfrac12(1,1,1,1,-1,-1,-1,-1)$ & $-1$ & $i$ \\
\bottomrule
\end{tabular}
\caption{\emph{This table summarizes the position of a few roots of $E_{8}$ in the nested decomposition of Proposition~\ref{prop:nested}: the outer base value in the $5$-orthoplex and the inner base value in the octahedron of the twistor line.}}
\label{tab:samples}
\end{table}

\section{Balanced Shells and the Octonionic Case}\label{sec:balanced}

The decompositions studied so far live on a single polytope that is itself a group or that carries a free action of a group. A second, more naive but very general, way of producing discrete Hopf decompositions is to take two copies of a finite set of unit elements. Let $U\subset S(A)$ be a finite set closed under multiplication and inverses; we define the \emph{balanced shell}
\begin{equation}\label{eq:balanced}
   P_{U}=\tfrac{1}{\sqrt2}\,(U\times U)\subset S(A^{2}),
\end{equation}
which has $|U|^{2}$ vertices. For $A=\CC$ and $U$ the regular decagon $C_{10}$ of the tenth roots of unity, $P_{U}$ is the vertex set of the decagonal duoprism; for $A=\HH$ and $U=\twoT$ or $\twoI$ it is a set of $576$ or $14\,400$ points of $S^{7}$; for $A=\OO$ the natural choice is the set $M_{240}$ of the units of an integral form of the octonions, which is not a group but a Moufang loop, and whose $240$ elements are the roots of $E_{8}$ \cite{Coxeter1973,ConwaySmith2003}.

\subsection{The associative case}

\begin{proposition}\label{prop:balanced}
Let $U$ be a finite group of unit complex numbers or quaternions. Then $\rhoA(P_{U})=U$, and the fibre over $w\in U$ is
\begin{equation}\label{eq:balanced-fibre}
   P_{U}\cap L_{w}=\Bigl\{\tfrac{1}{\sqrt2}(wv,v)\,:\,v\in U\Bigr\},
\end{equation}
which is congruent to $U$. The base $\sigma(U)$ lies on the equator of $S^{d}$ and is congruent to $U$ as well, and $|P_{U}|=|U|\cdot|U|$. The Hopf decomposition of $P_{U}$ is a discrete Hopf fibration with structure group $U$.
\end{proposition}

\noindent\emph{Proof.}
For $u,v\in U$ the ratio $uv^{-1}$ lies in $U$, and it is equal to $w$ if and only if $u=wv$. This proves \eqref{eq:balanced-fibre}. The map $v\mapsto\tfrac{1}{\sqrt2}(wv,v)$ is an isometry of $U$ onto the fibre, because left multiplication by a unit element is orthogonal, so that $\tfrac12\langle wv,wv'\rangle+\tfrac12\langle v,v'\rangle=\langle v,v'\rangle$. Since $\sigma$ maps the unit sphere of $A$ isometrically onto the equator, the base is congruent to $U$. Finally, the right diagonal action of $U$ preserves $P_{U}$ and has the fibres \eqref{eq:balanced-fibre} as orbits. \hfill$\square$

\subsection{The octonionic case}

If $U$ is a non-associative loop of unit octonions, the last step of the previous proof fails: the right diagonal multiplication by an element of $U$ does not preserve the Hopf ratio, there is no structure group and the fibres are not presented as orbits of a subgroup of it. The octonionic shells need therefore a separate argument, in which Artin's theorem gives the fibres and the Moufang identity
\begin{equation}\label{eq:moufang}
   (aw)(va)=a(wv)a,
\end{equation}
valid for all $a,w,v\in\OO$ \cite{Schafer1966,ConwaySmith2003}, gives the symmetries.

\begin{proposition}\label{prop:octonionic}
Let $U$ be a finite Moufang loop of unit octonions, i.e.\ a finite set of unit octonions closed under product and inverse. Then $\rho_{\OO}(P_{U})=U$, the fibre over $w\in U$ is again given by \eqref{eq:balanced-fibre} and is congruent to $U$, and the base $\sigma(U)$ is congruent to $U$. If $\sigma(U)$ is the vertex set of a polytope, the Hopf decomposition of $P_{U}$ is regular in the sense of Definition~\ref{def:regular}: the isometries
\begin{equation}\label{eq:Ta}
   T_{a}(x,y)=(axa,\,ya),\qquad a\in U,
\end{equation}
preserve $P_{U}$ and permute its fibres transitively.
\end{proposition}

\noindent\emph{Proof.}
For $u,v\in U$ the ratio $uv^{-1}$ lies in $U$. The identities $(wv)v^{-1}=w$ and $(uv^{-1})v=u$ involve only two elements, and they hold by Theorem~\ref{thm:artin}, so that $uv^{-1}=w$ is equivalent to $u=wv$, and \eqref{eq:balanced-fibre} follows. Left multiplication by a unit octonion is orthogonal, because the norm is multiplicative, and the congruence of fibres and base with $U$ is proved as in Proposition~\ref{prop:balanced}. The expression $axa$ is well defined by Artin's theorem, the map $T_{a}$ is an isometry of $\OO^{2}$ because left and right multiplications by $a$ are orthogonal, and it preserves $P_{U}$ because $U$ is closed under the product. By \eqref{eq:moufang},
\begin{equation*}
   T_{a}\bigl(\tfrac{1}{\sqrt2}(wv,v)\bigr)=\tfrac{1}{\sqrt2}\bigl(a(wv)a,\,va\bigr)=\tfrac{1}{\sqrt2}\bigl((aw)(va),\,va\bigr),
\end{equation*}
so that $T_{a}$ maps the fibre over $w$ onto the fibre over $aw$. Since $(w'w^{-1})w=w'$, the fibres are permuted transitively. \hfill$\square$

\medskip
For the Coxeter--Dickson units the balanced shell $P_{M_{240}}$ has $57\,600$ vertices in $S^{15}$, its Hopf decomposition has $240$ fibres, each of which is a copy of the Gosset polytope, and the base is again a Gosset polytope on the equator of $S^{8}$. This is a genuinely non-associative discrete Hopf decomposition: it is regular, but it is not a discrete Hopf fibration in the sense of Definition~\ref{def:fibration}, since there is no structure group. We collect the four main examples in Table~\ref{tab:balanced}.

\begin{table}[t]
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{lcccl}
\toprule
$U$ & algebra & $|U|$ & $|P_{U}|$ & fibre and base \\
\midrule
$C_{10}$ & $\CC$ & $10$ & $100$ & decagon ($H_{2}$) \\
$\twoT$ & $\HH$ & $24$ & $576$ & $24$-cell ($D_{4}$) \\
$\twoI$ & $\HH$ & $120$ & $14\,400$ & $600$-cell ($H_{4}$) \\
$M_{240}$ & $\OO$ & $240$ & $57\,600$ & Gosset polytope ($E_{8}$) \\
\bottomrule
\end{tabular}
\caption{\emph{Synoptic table of the balanced shells of Propositions~\ref{prop:balanced} and~\ref{prop:octonionic}. In each case the Hopf decomposition has $|U|$ fibres of $|U|$ vertices, and fibres and base are congruent to $U$; the last row is a Moufang loop and has no structure group.}}
\label{tab:balanced}
\end{table}

It is worth comparing the balanced shells with the decompositions of the previous sections. In a balanced shell fibre and base are the same polytope, which is the discrete shadow of the fact that, for a principal bundle with a group as fibre, the trivial bundle $G\times G\to G$ is always available. The decompositions of Sections~\ref{sec:complex} and~\ref{sec:gosset} are instead non-trivial: the fibre is a small subgroup, a square or a $24$-cell, the base is a different polytope, and the total space is not a product. In this sense, the $24$-cell over the octahedron and the Gosset polytope over the $5$-orthoplex are the discrete analogues of the non-trivial Hopf bundles, while the balanced shells are the analogues of trivial bundles.

\section{Exact Verification and Reproducibility}\label{sec:repro}

All the proofs of this paper are complete without computer assistance. Nevertheless, a decomposition of a polytope is a statement about many explicit points, and explicit lists, tables and symmetry claims are notoriously prone to sign errors, as Remark~\ref{rmk:sides} shows. For this reason the explicit statements have been checked by a single script, \texttt{verify\_hopf\_v6.py}, provided as an ancillary file, which uses only the standard library of Python and runs in about one minute on a laptop.

The script works in exact arithmetic over $\QQ$, $\QQ(\sqrt2)$ and $\QQ(\sqrt5)$, representing an element of $\QQ(\sqrt d)$ as a pair of rational numbers, so that no floating-point number is ever used. It performs $105$ checks, among which:
\begin{itemize}[leftmargin=1.6em]
\item the invariance of $\rhoC$ under left multiplication by $i$, its non-invariance under right multiplication (Remark~\ref{rmk:sides}), and the M\"obius formula \eqref{eq:mobius} on all pairs of Hurwitz units;
\item the six fibres \eqref{eq:24cell-fibres} and Table~\ref{tab:ratios};
\item for each of the eight rows of Table~\ref{tab:orbit}: the cyclic group $C$, the coincidence of the fibres with the cosets $Cg$, the regularity of the polygons, the fact that each fibre is the intersection of $G$ with a plane, and the recognition of the base;
\item the ten orbits \eqref{eq:ten-orbits}, their coincidence with the fibres of $\rhoH$, the inner-product profile of the $24$-cell on each fibre, the $5$-orthoplex, the invariance of $\Phi$ and of the partition under \eqref{eq:symm}, and the transitivity on the fibres;
\item the sixty squares of Proposition~\ref{prop:nested}, their symmetries and transitivity, the octahedra on the twistor lines, the $A_{1}\times A_{1}$ subsystems, the invariant of Remark~\ref{rmk:left-nested}, the refinement of Proposition~\ref{prop:varying} with its symmetries, its transitivity and the count of orthogonal squares, and Table~\ref{tab:samples};
\item the four balanced shells of Table~\ref{tab:balanced}, including the closure, the inverse property and the non-associativity of $M_{240}$, a test of the identity \eqref{eq:moufang} on a random sample, and the count of the $3150$ subsystems $D_{4}$ of $E_{8}$;
\item the eighteen fibres of the Barnes--Wall vectors recalled in Section~\ref{sec:conclusions}.
\end{itemize}
The loop $M_{240}$ is constructed without any choice by hand: the script runs over the thirty Steiner systems $S(3,4,8)$ on the coordinates of $\OO$ and keeps those for which the $16$ units $\pm e_{a}$ together with the $224$ elements $\tfrac12(\pm e_{a}\pm e_{b}\pm e_{c}\pm e_{d})$, with $\{a,b,c,d\}$ a block of the system, are closed under the octonionic product; seven of the thirty systems pass the test, and the script uses the first of them. The bases are recognised by comparing their normalised inner-product profiles with those of explicit models of the Platonic and Archimedean solids; this is a check of the statements, while their proofs are given in the text. The orders of the groups mentioned after Propositions~\ref{prop:gosset} and~\ref{prop:nested} are computed with the optional library SymPy.

Each run writes a new directory containing the log, a JSON file with all the results and a manifest with the SHA-256 hashes of the script and of the outputs, together with the Python version, the platform and the list of known limitations. The recorded run accompanying this paper reports $105$ checks out of $105$ passed.

\section{Conclusions and Future Developments}\label{sec:conclusions}

In this work we showed that the decompositions of the most symmetric polytopes of dimensions four and eight along the fibres of the Hopf maps, some of which have been known for a long time in scattered forms, are instances of a single principle: a finite subgroup of the structure group of the Hopf fibration acts freely on the polytope, each fibre is one of its orbits, and the Hopf map becomes the orbit map. For finite groups of unit quaternions this gives a uniform proof of the eight complex Hopf decompositions of the $24$-cell, of the $600$-cell and of the binary octahedral group, with fibres the root systems of rank two and bases the Platonic and Archimedean solids. For the Gosset polytope the principle gives the decomposition into ten $24$-cells described by Manton \cite{Manton1987}, i.e.\ into ten $D_{4}$ subsystems lying on quaternionic lines over the vertices of the $5$-orthoplex, of which we exhibited a transitive group of symmetries. The refinement into sixty squares induced by the structure group is regular and is a discrete twistor fibration; the one given by a fixed left complex structure is not regular, while a left complex structure that varies with the fibre can give a regular refinement of a different kind. The octonionic shells do not follow from the orbit principle. For them Artin's theorem and the Moufang identities take the place of the structure group, and they give regular decompositions of the balanced shells, including a genuinely non-associative one with $57\,600$ vertices built on the Coxeter--Dickson units.

It is mesmerizing how a single formula, the ratio $xy^{-1}$, and a single observation, that the scalars of a Hopf fibration act on one side and the symmetries of the base on the other, reproduce at the discrete level the whole hierarchy of the classical Hopf fibrations, from the Dirac monopole to the twistor space. Intriguingly, a point where the discrete theory needs some care is the refinement into squares, where a choice that is harmless for a single $24$-cell can destroy the symmetry of the Gosset polytope, as in Remark~\ref{rmk:left-nested}, or preserve it in an unexpected way, as in Proposition~\ref{prop:varying}.

Several questions remain open. It would be definitely interesting to determine the full stabiliser, in the Weyl group $W(E_{8})$, of the partition of the Gosset polytope into ten $24$-cells and of its refinement into sixty squares, of which we only exhibited subgroups of orders $23\,040$ and $7680$, and to classify all the regular refinements into sixty squares. A second natural question concerns the octonionic Hopf fibration $S^{15}\to S^{8}$ beyond balanced shells: Dixon \cite{Dixon1995} showed that the inner shell of the Barnes--Wall lattice $\Lambda_{16}$ is fibred by the octonionic Hopf map over the inner shell of $\ZZ^{9}$, with fibre the inner shell of $E_{8}$, and a related picture is given in \cite{AltschulerPerezGarrido2006}. In our language, the $4320$ minimal vectors are divided into eighteen Gosset polytopes over the vertices of the $9$-orthoplex. The existence of this decomposition is therefore known; what we leave open is whether it is regular in the sense of Definition~\ref{def:regular}, which symmetries it has, and whether it admits refinements analogous to those of Section~\ref{sec:gosset}. Finally, the complex and quaternionic decompositions of this paper are finite principal bundles with explicit structure groups, and they are therefore the natural arena for discrete connections and lattice gauge fields in the sense of Manton \cite{Manton1987}; in the quantum-information setting, where the complex and quaternionic Hopf fibrations describe one and two qubits \cite{MosseriDandoloff2001}, they single out finite sets of states with a large symmetry. All in all, we have presented evidence that the discrete Hopf decompositions are a coherent and computationally robust chapter of the geometry of polytopes, and the next steps of our investigation will clearly include the octonionic case and the study of discrete connections on these finite bundles.

\section*{Declarations}

\subsection*{Use of Generative AI}

This draft was developed, checked and polished with the aid of Claude Opus 5.6 following the specific requests of the Author.

\subsection*{Data and Code Availability}
The verification script \texttt{verify\_hopf\_v6.py}, a README with the command to run it, and the recorded run (log, JSON output and manifest with SHA-256 hashes) are provided as ancillary files with this article.

\subsection*{Reproducibility}
\begin{itemize}[leftmargin=1.25em]
\item Code and recorded outputs are provided with a README and a one-command entry point (\texttt{python verify\_hopf\_v6.py}).
\item Environment: Python $\geq3.9$, standard library only; SymPy is optional and is used only to report two group orders.
\item The computation is deterministic and exact; the only random sample (a test of the Moufang identity) uses a fixed seed.
\item Every table and explicit list of the paper is regenerated by the script.
\end{itemize}

\subsection*{Conflicts of Interest}
The author declares no competing interests.

\subsection*{Funding}
This research received no specific funding.

\end{document}